\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=29mm,top=26mm,bottom=27mm]{geometry}
\usepackage{microtype}
\usepackage{mathtools}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Sharp stability for the Zhang projection and mixed-volume Bezout inequalities},
  pdfsubject={Optimal stability exponents for affine inequalities with simplex equality cases},
  pdfkeywords={projection body, mixed volume, covariogram, simplex, quantitative stability}
}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Sn}{\mathbb{S}^{n-1}}
\newcommand{\Dt}{\Delta}
\newcommand{\bd}{\partial}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\dS}{d_{\mathrm{simp}}}
\newcommand{\ZZ}{\mathcal Z}
\newcommand{\bx}{\boldsymbol x}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}

\title[Sharp stability for Zhang and B\'ezout inequalities]{Sharp stability for the Zhang projection and mixed-volume B\'ezout inequalities}
\date{December 1, 2026}

\begin{document}

\begin{abstract}
We prove stability with optimal exponent \(1/(n-1)\) in Banach--Mazur distance for Zhang's projection inequality and its higher-order versions. The proof controls the surface area measure away from the facet normals of a minimum-volume enclosing simplex by integrating covariogram deficits near its edge directions. A boundary graph estimate recovers the distances from the vertices of the simplex to the body. The classical projection deficit is bounded in terms of the mixed-volume B\'ezout constant, even when the test pairs consist only of a segment and the corresponding translate intersection. This gives the same sharp stability exponent for the B\'ezout inequalities. We compute all the B\'ezout constants of a simplex with one vertex truncated.
\end{abstract}

\maketitle

\section{Introduction}

Let \(K\subset\R^n\) be a convex body, meaning a compact convex set with nonempty interior, and let \(n\geq 2\). We write \(\abs K\) for its volume, \(V\) for mixed volume with \(V(K[n])=\abs K\), and \(K[j]\) for \(j\) repeated arguments. We measure distance to a simplex by
\[
 \dS(K)=\inf\{\lambda\geq 1:\ T\subset K\subset x+\lambda T
              \text{ for an \(n\)-simplex \(T\) and \(x\in\R^n\)}\}.
\]
This is the affine Banach--Mazur distance from \(K\) to the class of simplices.

Zhang's projection inequality \cite{Zhang} states that
\[
 \abs K^{n-1}\abs{\Pi^\circ K}\geq n^{-n}\binom{2n}{n}.
\]
Here \(\Pi^\circ K\) is the polar of the projection body. Equality holds exactly for simplices. B\"or\"oczky \cite[Theorem 3]{Boroczky} bounded \(\dS(K)-1\) by a dimensional constant times the \(1/n\) power of the relative deficit. His vertex truncations \cite[Example 19]{Boroczky} show that a power larger than \(1/(n-1)\) is impossible. We attain \(1/(n-1)\), including for the higher-order projection inequalities of Haddad, Langharst, Putterman, Roysdon and Ye \cite[Corollary 1.3]{HLPRY}.

For \(m\geq 1\), set \(N=nm\) and \(B_{n,m}=\binom{N+n}{n}\). For \(\bx=(x_1,\ldots,x_m)\in(\R^n)^m\), define
\[
 A_{\bx}=\conv\{0,x_1,\ldots,x_m\},\qquad
 a_K(\bx)=\frac{V(K[n-1],A_{\bx})}{\abs K},\qquad
 Q_m(K)=\{\bx:a_K(\bx)\leq 1\}.
\]
In the convention of \cite[Definition 1]{HLPRY}, \(Q_m(K)=-n\abs K\,\Pi^{\circ,m}K\). We use the relative deficit
\begin{equation}\label{eq:Zdef}
 \ZZ_m(K)=\frac{\abs{Q_m(K)}}{B_{n,m}\abs K^m}-1
    =\frac{n^{nm}\abs K^{nm-m}\abs{\Pi^{\circ,m}K}}{B_{n,m}}-1.
\end{equation}
The first volume in \eqref{eq:Zdef} is taken in \(\R^{nm}\). All these deficits are affine invariant.

\begin{theorem}\label{thm:zhang}
For each \(n\geq2\) and \(m\geq1\) there is \(C_{n,m}<\infty\) such that every convex body \(K\subset\R^n\) satisfies
\begin{equation}\label{eq:main-z}
 \dS(K)-1\leq C_{n,m}\,\ZZ_m(K)^{1/(n-1)}.
\end{equation}
More precisely, let \(S\) be any minimum-volume simplex containing \(K\), and let \(F\) be an affine map taking \(S\) to a regular simplex \(S_*\) of circumradius \(1\) centered at the origin. Then
\begin{equation}\label{eq:main-h}
 \dH(FK,S_*)\leq C_{n,m}\,\ZZ_m(K)^{1/(n-1)}.
\end{equation}
The exponents in \eqref{eq:main-z} and \eqref{eq:main-h} are optimal for each \(n,m\).
\end{theorem}

For \(2\leq r\leq n\), the mixed-volume B\'ezout constant \(b_r(K)\) is the supremum of
\[
 \frac{\abs K^{r-1}V(K[n-r],A_1,\ldots,A_r)}
      {\prod_{i=1}^r V(K[n-1],A_i)}
\]
over compact convex sets \(A_i\) that are not singletons. Soprunov and Zvavitch \cite{SZ} proved that \(b_r=1\) for simplices. Langharst and Wang \cite[Theorem 1.2]{LW} proved the converse for arbitrary convex bodies, and showed that for \(r=2\) a smaller family of test pairs suffices. Write \(R_K(A,B)\) for the quotient defining \(b_2\). We denote the supremum for their smaller family by
\begin{equation}\label{eq:betadef}
 \beta(K)=\sup_{x\in\operatorname{int}(K-K)\setminus\{0\}}
           R_K\bigl([0,x],\,K\cap(K-x)\bigr).
\end{equation}

\begin{theorem}\label{thm:bezout}
For \(n\geq2\),
\begin{equation}\label{eq:bridge-intro}
 \frac{\ZZ_1(K)}{1+\ZZ_1(K)}
 \leq \left(\binom{2n}{n}-1\right)\bigl(\beta(K)^{n-1}-1\bigr).
\end{equation}
Consequently there is \(C_n<\infty\) such that
\begin{equation}\label{eq:main-b}
 \dS(K)-1\leq C_n\,(\beta(K)-1)^{1/(n-1)}
             \leq C_n\,(b_r(K)-1)^{1/(n-1)},\qquad 2\leq r\leq n.
\end{equation}
The exponent in each of these bounds is optimal.
\end{theorem}

After fixing the enclosing simplex, we bound the integral of the distance from the outer unit normals of \(K\) to the facet normals of the simplex by a constant times the projection deficit. The proof uses the facet centroids of the minimizing simplex. It then recovers a vertex distance \(d\) by integrating the slope of a boundary graph in a tube with cross section of radius proportional to \(d\). The slope integral is at least a dimensional multiple of \(d^{n-1}\).

\section{Covariogram deficit and surface area}\label{sec:cov}

We use two standard facts about mixed volumes \cite[Theorems 5.1.7 and 7.2.1]{Schneider}. For a compact convex set \(B\), with support function \(h_B(u)=\sup_{y\in B}\ip{y}{u}\), they give
\begin{equation}\label{eq:standard}
 V(K[n-1],B)=\frac{1}{n}\int_{\Sn} h_B\,dS_K,\qquad
 V(K[n-1],B)\geq \abs K^{(n-1)/n}\abs B^{1/n}.
\end{equation}
The measure \(S_K\) is the pushforward of boundary area by the outer unit normal, defined almost everywhere on \(\bd K\). The formulas extend to lower-dimensional \(B\) by continuity. For a simplex \(S\) with barycentric functions \(\lambda_i\), denote the linear part of \(\lambda_i\) by \(\dot\lambda_i\). For any compact convex \(B\),
\begin{equation}\label{eq:simplex-functional}
 \frac{V(S[n-1],B)}{\abs S}
       =\sum_{i=0}^n -\min_{y\in B}\dot\lambda_i(y).
\end{equation}
Indeed, the outer unit normal of facet \(i\) is \(-H_i\nabla\lambda_i\), where \(H_i\) is the altitude to that facet. The product of its area with \(H_i\) is \(n\abs S\).

For \(\bx\in\R^{nm}\), write
\[
 K_{\bx}=\{y:y+A_{\bx}\subset K\}=K\cap\bigcap_{i=1}^m(K-x_i),
 \qquad g_K(\bx)=\abs{K_{\bx}},\qquad G_K(\bx)=(1-a_K(\bx))_+^n .
\]
We set \(g_K=0\) when the intersection is empty. The set \(Q_m(K)\) is a convex body containing the origin in its interior. In fact \(a_K\) is continuous, positively homogeneous and subadditive by mixed-volume monotonicity and \(A_{\bx+\boldsymbol y}\subset A_{\bx}+A_{\boldsymbol y}\). It is strictly positive away from \(0\) by the mixed-volume projection formula for a nontrivial segment contained in \(A_{\bx}\). Affine invariance of \(\ZZ_m\) follows from covariance under applying the same linear map in each component, with \(Q_m\) unaffected by translations of \(K\).

If \(K_{\bx}\) is nonempty, \(K_{\bx}+A_{\bx}\subset K\). Combining multilinearity and \eqref{eq:standard} gives
\begin{equation}\label{eq:pointwise}
 0\leq g_K(\bx)/\abs K\leq G_K(\bx).
\end{equation}
Integrating the product of indicator functions defining \(g_K\) gives \(\int g_K=\abs K^{m+1}\). By positive homogeneity, the volume of \(\{a_K\leq t\}\) is \(t^{nm}\abs{Q_m(K)}\) for \(t\geq0\). Thus
\begin{equation}\label{eq:integrated}
 \int_{\R^{nm}} G_K=\frac{\abs{Q_m(K)}}{B_{n,m}},\qquad
 \int_{\R^{nm}}\left(G_K-\frac{g_K}{\abs K}\right)=\abs K^m\,\ZZ_m(K).
\end{equation}
For a simplex \(S\), the constraints on \(S_{\bx}\) are \(\lambda_i(y)\geq-\min_{z\in A_{\bx}}\dot\lambda_i(z)\). They cut out a translate of \((1-a_S(\bx))S\) when \(a_S(\bx)<1\). Hence \(\ZZ_m(S)=0\).

The equality case reduces to the classical Rogers--Shephard equality theorem \cite{RS}. The integrand in \eqref{eq:integrated} is continuous, since the translated indicators in \(g_K\) vary continuously in \(L^1\). When the integral vanishes, set \(x_2=\cdots=x_m=0\) in the resulting pointwise equality. For one displacement the equality gives \(K-K=Q_1(K)\). Indeed, a displacement in \(K-K\) gives a translated segment in \(K\), hence \(a_K\leq1\), while \(a_K<1\) forces \(g_K>0\). Integrating the one-displacement equality yields \(\abs{K-K}=\binom{2n}{n}\abs K\), so \(K\) is a simplex.

\begin{lemma}\label{lem:outer}
A minimum-volume enclosing simplex exists for every convex body. The centroid of each of its facets belongs to the body.
\end{lemma}

\begin{proof}
Translate a ball of radius \(r>0\) inside \(K\) to the origin. The volume of any enclosing simplex with a vertex \(v\ne0\) is at least
\(\abs v\,\kappa_{n-1}r^{n-1}/n\), by taking the cone from \(v\) to the \((n-1)\)-disk of radius \(r\) in \(v^\perp\). Here \(\kappa_{n-1}\) is the volume of its unit disk. A minimizing sequence thus has bounded vertices. A convergent subsequence gives an enclosing simplex with the minimum volume.

Suppose the centroid \(c_i\) of facet \(i\) lies outside \(K\). Choose an affine function \(\phi\) on the facet plane such that \(\phi(c_i)>0\) and \(\phi<0\) on the intersection of \(K\) with the facet, by strict separation. If the intersection is empty, take \(\phi=1\) there. Extend \(\phi\) affinely with \(\phi(v_i)=0\) at the opposite vertex \(v_i\). Replace \(\lambda_i\geq 0\) by \(\lambda_i\geq t\phi\), keeping the other inequalities. The new simplex contains \(K\) for sufficiently small \(t>0\), because \(\lambda_i\) is strictly positive on the compact subset of \(K\) where \(\phi\geq0\). Its vertices other than \(v_i\) are \(v_i+(v_j-v_i)/(1+t\phi(v_j))\). The derivative at \(t=0\) of its volume divided by the old volume is \(-\sum_{j\ne i}\phi(v_j)=-n\phi(c_i)<0\). This contradicts minimality.
\end{proof}

When a minimum-volume enclosing simplex has been normalized to \(S_*\), the body \(K\) contains the fixed simplex formed by the facet centroids of \(S_*\). In this position a sufficiently small \(\ZZ_m(K)\) forces arbitrarily small \(\dH(K,S_*)\), uniformly in \(K\). To see this, take a sequence with deficits tending to zero and pass to a Hausdorff limit using Blaschke's selection theorem. The limit contains the centroid simplex. The gauges \(a_K\) converge uniformly on the unit sphere of \(\R^{nm}\) by continuity of mixed volumes in both \(K\) and \(A_{\bx}\) on the relevant compact sets. On that sphere they have a uniform positive lower bound by monotonicity in \(K[n-1]\), using the fixed inner simplex in the numerator and \(\abs{S_*}\) in the denominator. Thus the radial functions of \(Q_m(K)\) converge uniformly, and \(\ZZ_m(K)\) converges by \eqref{eq:Zdef}. The limit is therefore a simplex. If it were a proper subset of \(S_*\), a slightly dilated copy of the limiting simplex would have volume strictly below \(\abs{S_*}\) and contain the sequence eventually, contradicting minimality. This proves the asserted uniform proximity.

For the local estimates we write \(S=S_*\) and \(\mathcal N(S)=\{\nu_0,\ldots,\nu_n\}\) for its outer unit facet normals. Define
\[
 E(K,S)=\int_{\Sn}\dist(u,\mathcal N(S))\,dS_K(u),
\]
where distance on the sphere is measured by the Euclidean norm.

\begin{proposition}\label{prop:measure}
Assume \(K\subset S\) contains the facet centroids of \(S\). If \(\dH(K,S)\) is sufficiently small, depending only on \(n\), then
\[
 E(K,S)\leq C_{n,m}\,\ZZ_m(K).
\]
\end{proposition}

\begin{proof}
Set \(s=1-1/(2n)\) and \(t_0=(1+s)/2\). For \(i\ne j\), let
\[
 B_{ij}=K\cap\{\lambda_i+\lambda_j\geq s\},\qquad
 D_{ij}=1-\frac{V(K[n-1],B_{ij})}{\abs K}.
\]
The sets \(B_{ij}\) are nonempty when \(\dH(K,S)\) is sufficiently small. The number \(D_{ij}\) is between \(0\) and \(1\).

Fix distinct indices \(i,j\). At \(\bx_0=(t_0(v_i-v_j),0,\ldots,0)\), formula \eqref{eq:simplex-functional} gives \(a_S(\bx_0)=t_0<1\). There is an open ball \(U_{ij}\) about \(\bx_0\) in \(\R^{nm}\) and a constant \(\gamma_n>0\) such that, for all \(\bx\in U_{ij}\),
\begin{equation}\label{eq:neighborhood}
 a_S(\bx)\leq 1-\gamma_n,\qquad
 -\dot\lambda_j(x_1)+\min_{z\in A_{\bx}}(\dot\lambda_i+\dot\lambda_j)(z)\geq s .
\end{equation}
For the second inequality, the expression is continuous in \(\bx\) and equals \(t_0\) at \(\bx_0\). Since \(K\) is close to \(S\), monotonicity gives \(a_K(\bx)\leq (\abs S/\abs K)a_S(\bx)\leq 1-\gamma_n/2\) on \(U_{ij}\).

If \(y\in K_{\bx}\), then \(y,y+x_1\in S\), so \(\lambda_j(y)\geq-\dot\lambda_j(x_1)\), and \(\lambda_i(y)\geq0\). The second part of \eqref{eq:neighborhood} gives \(K_{\bx}+A_{\bx}\subset B_{ij}\). The argument of \eqref{eq:pointwise}, now with this inclusion, gives, throughout \(U_{ij}\),
\[
 \frac{g_K(\bx)}{\abs K}\leq (1-a_K(\bx)-D_{ij})_+^n .
\]
The bound also holds if \(K_{\bx}\) is empty. For \(\gamma_n/2\leq c\leq1\) and \(0\leq D\leq1\), one has
\(c^n-(c-D)_+^n\geq (\gamma_n/2)^n D\). This follows from \(1-(1-t)^n\geq t\) for \(0\leq t\leq1\) if \(D\leq c\), and from \(D\leq1\) otherwise. Integrating on \(U_{ij}\) and using \eqref{eq:integrated}, we obtain
\begin{equation}\label{eq:D-bound}
 D_{ij}\leq C_{n,m}\,\ZZ_m(K).
\end{equation}
The constants may be taken uniform over the finitely many pairs in \(S\).

For \(u\in\Sn\), set \(a_i=\ip{u}{v_i}\), \(M=\max_i a_i\), and let \(G(u)\) be \(M\) minus the second smallest of the \(a_i\). Choose \(j\) attaining the minimum and \(i\ne j\) attaining the minimum among the remaining indices. Every point of \(B_{ij}\) has \(\lambda_i+\lambda_j\geq s\), and both \(a_i\) and \(a_j\) are at most \(M-G(u)\). Therefore \(h_{B_{ij}}(u)\leq M-sG(u)\). Since \(K\) contains \(c_j\) and at least one of the \(n\) vertex values other than \(a_j\) is \(M\),
\[
 h_K(u)\geq \ip{u}{c_j}\geq M-\frac{n-1}{n}G(u).
\]
Consequently \(\sum_{i<j}(h_K-h_{B_{ij}})(u)\geq G(u)/(2n)\), as all summands are nonnegative.

To relate \(G(u)\) to normals, use the affine function that equals \(a_j\) at \(v_j\) and \(M\) at every other vertex. Its gradient is a nonzero positive multiple of \(\nu_j\). The values at the vertices differ from \(\ip{u}{\cdot}\) by at most \(G(u)\). Thus the gradient differs from \(u\) by at most \(C_n G(u)\), since the vertices of \(S\) are fixed and affinely independent. Normalizing this gradient gives \(\dist(u,\mathcal N(S))\leq 2C_n G(u)\). The integral of \(h_K-h_{B_{ij}}\) is \(n\abs K D_{ij}\) by \eqref{eq:standard}. Integrating the sum and using \eqref{eq:D-bound} proves the estimate.
\end{proof}

\section{Recovering the vertices}\label{sec:inverse}

\begin{lemma}\label{lem:inverse}
Assume \(K\subset S=S_*\) contains the facet centroids of \(S\). There are constants \(\eta_n,c_n>0\) such that
\[
 E(K,S)\geq c_n\,\dH(K,S)^{n-1}
 \quad\text{if}\quad \dH(K,S)\leq\eta_n.
\]
\end{lemma}

\begin{proof}
Fix a vertex of \(S\). Use affine coordinates sending it to \(0\) and the others to \(e_1,\ldots,e_n\), so the enclosing simplex is now
\[
 \Dt=\{x\in\R^n:\ x_k\geq0,\ \textstyle\sum_{k=1}^n x_k\leq1\}.
\]
The change affects distances and \(E\) by factors bounded in terms of \(n\). For an invertible linear map \(L\), on a boundary point of outer normal \(u\) the transformed normal is \(L^{-T}u/\abs{L^{-T}u}\) and the boundary area factor is \(\abs{\det L}\abs{L^{-T}u}\). The map on unit normals is bi-Lipschitz and sends \(\mathcal N(S)\) to \(\mathcal N(\Dt)\). There are just \(n+1\) choices for the vertex, up to the symmetries of \(S_*\).

Set \(d=\min_{x\in K}\sum_k x_k\) in these coordinates. If \(d=0\), then \(0\in K\), so this vertex needs no estimate. Otherwise choose a minimizer \(z\) and an index \(i\) with \(z_i\geq d/n\). Throughout the rest of the proof, all constants depend only on \(n\), and \(d\) can be assumed small by decreasing \(\eta_n\). Let \(c_i\) be the centroid of \(\Dt\cap\{x_i=0\}\), and let \(p\) be the centroid of \(\Dt\). Put \(\theta=1/(2n)\). The points \(p\) and \(c_i+\theta e_i\) are interior to \(\Dt\). Fix \(\rho>0\) such that the balls of radius \(2\rho\) about these points lie inside \(\Dt\), for every \(i\). The balls of radius \(\rho\) then lie inside \(K\) if \(\dH(K,\Dt)\leq\rho\), by the support-function description of Hausdorff distance.

Project onto the coordinates other than \(i\), writing \(x_{\hat i}\) for this projection. On the projected body define the lower boundary graph
\[
 f(y)=\min\{x_i:x\in K,\ x_{\hat i}=y\}.
\]
It is convex and nonnegative. With \(a=(c_i)_{\hat i}\) we have \(f(a)=0\), and \(f\leq\theta\) on the \((n-1)\)-ball \(B(a,\rho)\). The latter bound follows by taking the lifts at height \(\theta\) in \(B(c_i+\theta e_i,\rho)\).

Choose \(\alpha>0\) small enough that \(\alpha(1+\sqrt{n-1}\rho)\leq1/(2n)\) and \(\alpha\leq1/2\). Set
\[
 \tau=\alpha d,\qquad q=(1-\tau)z+\tau p,\qquad b=q_{\hat i},
 \qquad r_0=\tau\rho .
\]
By convexity \(B(q,r_0)\subset K\). Its lifts at height \(q_i\) show that \(f\leq q_i\leq(1+\alpha)d\) on \(B(b,r_0)\). Also, on this projected ball,
\[
 \sum_k y_k\leq d-z_i+\tau(1+\sqrt{n-1}\rho)
            \leq d-\frac{d}{2n}.
\]
The constraint \(\sum_k x_k\geq d\) on \(K\) gives \(f(y)\geq d/(2n)\) on \(B(b,r_0)\).

Take \(r_*=\kappa d\) for a fixed \(\kappa>0\) small enough that \(r_*\leq r_0/4\) and \(\theta r_*/\rho\leq d/(4n)\). For \(y\in B(a,r_*)\), convexity from \(a\) along a radius of \(B(a,\rho)\) gives \(f(y)\leq d/(4n)\). For small \(d\) the centers \(a,b\) are distinct, since \(a\) is fixed and \(b\) tends to the origin.

We next bound the slopes along the tube with axis \([b,a]\) and cross section a disk of radius \(r_*\) orthogonal to \(a-b\). At \(y_t=(1-t)b+ta\), \(0\leq t\leq1\), the projected ball of radius
\(r(t)=(1-t)r_0+t\rho\) lifts to \(K\) at height \(H(t)=(1-t)q_i+t\theta\), by interpolation of the two horizontal disks in \(K\). Thus \(0\leq f\leq H(t)\) on that projected ball. Each tube point at distance at most \(r_*\) from \(y_t\) has a ball of radius \(r(t)/2\) about it within the same projected ball. A supporting affine function for \(f\) there has gradient norm at most \(2H(t)/r(t)\). This is uniformly bounded by a constant \(C_n\), since \(q_i/r_0\) and \(\theta/\rho\) are bounded.

The tube lies in the interior of the projection. The lower graph is locally Lipschitz there, and at almost every point its outer unit normal is
\[
 \frac{(\nabla f(y),-1)}{\sqrt{1+\abs{\nabla f(y)}^2}},
\]
where \(-1\) occupies slot \(i\) before normalization. Every facet normal of \(\Dt\) other than \(-e_i\) has nonnegative \(i\)-th component. The distance to each such normal is at least \(1/\sqrt{1+C_n^2}\), and the distance to \(-e_i\) is at least \(\abs{\nabla f(y)}/\sqrt{1+C_n^2}\). The bounded slopes and the graph area formula therefore give
\begin{equation}\label{eq:gradient}
 E(K,\Dt)\geq c_n\int_{\mathrm{tube}}\abs{\nabla f(y)}\,dy .
\end{equation}
Each line in the tube parallel to \(a-b\) joins a point with \(f\geq d/(2n)\) to a point with \(f\leq d/(4n)\). Integrate the derivative along these lines and then over the cross section. The integral in \eqref{eq:gradient} is at least
\(\kappa_{n-2}r_*^{n-2}d/(4n)\), with \(\kappa_0=1\) in the one-dimensional projection. We conclude \(E(K,\Dt)\geq c_n d^{n-1}\). Since \(\dist(0,K)\leq\abs z\leq\sum_k z_k=d\), this bounds the required vertex distance. Returning to \(S_*\) and applying the bound at each vertex proves the lemma. Indeed, \(x\mapsto\dist(x,K)\) is convex, so its maximum over \(S_*\) is the maximum of the vertex distances.
\end{proof}

\begin{proof}[Proof of the estimates in Theorem~\ref{thm:zhang}]
Normalize any minimum-volume enclosing simplex to \(S_*\). For small \(\ZZ_m(K)\) the proximity following Lemma~\ref{lem:outer} makes Proposition~\ref{prop:measure} and Lemma~\ref{lem:inverse} applicable. Their combination proves \eqref{eq:main-h} in this range. Outside that range use \(\dH(K,S_*)\leq\diam S_*\) and increase the constant.

If \(\delta=\dH(K,S_*)\) and \(r_*\) is the inradius of \(S_*\), then for \(\delta<r_*\),
\((1-\delta/r_*)S_*\subset K\subset S_*\). Indeed \(h_K\geq h_{S_*}-\delta\) on \(\Sn\), and \(h_{S_*}\geq r_*\) there. This gives \(\dS(K)-1\leq 2\delta/r_*\) for small \(\delta\). For the rest of the range, the centroid simplex in \(K\) contains a fixed ball centered at the origin, so \(\dS(K)\) has an upper bound depending only on \(n\). This proves \eqref{eq:main-z}. Sharpness is shown in Section~\ref{sec:sharp}.
\end{proof}

\section{From the B\'ezout constant to the projection deficit}

Write \(L_K(B)=V(K[n-1],B)\). All the B\'ezout constants are finite. Indeed, if \(L_K(B)\) is fixed, the mixed-volume projection formula applied to a segment of length \(\diam B\) contained in \(B\) bounds \(\diam B\) in terms of \(K\) and \(L_K(B)\). By homogeneity and independent translation of the arguments, the suprema can be restricted to uniformly bounded sets. We have
\[
 1\leq\beta(K)\leq b_2(K)\leq b_r(K).
\]
The first inequality follows by taking a displacement tending to zero and using continuity, since the corresponding intersection tends to \(K\). For example, if \(K\) contains the radius \(r\) ball centered at \(0\) then \(K\cap(K-tu)\) contains \((1-t/r)K\) for \(u\in\Sn\) and \(0<t<r\). The last inequality follows by inserting \(K\) in the extra arguments.

\begin{proof}[Proof of Theorem~\ref{thm:bezout}]
Fix \(u\in\Sn\), let \(I=[0,u]\), and put \(B_t=K\cap(K-tu)\) for \(t\geq0\). Let \(P\) and \(P_t\) be the orthogonal projections of \(K\) and \(B_t\) onto \(u^\perp\). Put \(p=\abs P_{n-1}\), \(F(t)=\abs{P_t}_{n-1}/p\), with \(F=0\) when \(B_t\) is empty, and \(a=L_K(I)/\abs K=p/(n\abs K)\). For \(0<t<\ell\), where \(\ell\) is the length of a longest chord parallel to \(u\), the displacement \(tu\) lies in \(\operatorname{int}(K-K)\). Use the test pair from \eqref{eq:betadef}, cancelling the scale \(t\) in the segment. The mixed-volume projection formula \cite[Theorem 5.3.1]{Schneider}, followed by Minkowski's first inequality in \(u^\perp\), gives
\[
 F(t)^{1/(n-1)}
 \leq \frac{V_{n-1}(P[n-2],P_t)}{p}
 = \frac{V(K[n-2],I,B_t)}{L_K(I)}
 \leq\beta(K)\frac{L_K(B_t)}{\abs K}
 \leq\beta(K)(1-at).
\]
The last inequality uses \(B_t+tI\subset K\). The projection formula and first inequality include \(n=2\), with one-dimensional volume on \(u^\perp\). Except possibly at the longest chord length, this proves \(F(t)\leq\beta(K)^{n-1}(1-at)_+^{n-1}\) for all \(t\geq0\).

The points of \(P_s\) index the fibers of \(K\) along \(u\) with length at least \(s\). Integrating fiber lengths gives
\[
 \frac{g_K(tu)}{\abs K}=1-na\int_0^t F(s)\,ds
\]
for the one-displacement covariogram. Hence, for \(tu\in Q_1(K)\),
\[
 \frac{g_K(tu)}{\abs K}\geq
 1-\beta(K)^{n-1}\bigl(1-(1-at)^n\bigr).
\]
Subtract this lower bound from \(G_K(tu)=(1-at)^n\). The integrand in \eqref{eq:integrated} is zero off \(Q_1(K)\) by \eqref{eq:pointwise}, and on \(Q_1(K)\) we have
\[
 G_K-\frac{g_K}{\abs K}\leq(\beta(K)^{n-1}-1)(1-G_K).
\]
Its integral is \(\abs K\,\ZZ_1(K)\), while \(\int_{Q_1(K)}(1-G_K)=(1-B_{n,1}^{-1})\abs{Q_1(K)}\). This proves \eqref{eq:bridge-intro}. For \(\beta(K)-1\) sufficiently small this yields \(\ZZ_1(K)\leq C_n(\beta(K)-1)\), and Theorem~\ref{thm:zhang} gives \eqref{eq:main-b}. For the remaining values of \(\beta(K)\), use the dimensional upper bound on \(\dS(K)\) from Lemma~\ref{lem:outer}. Section~\ref{sec:sharp} proves optimality.
\end{proof}

\section{A simplex with one vertex truncated}\label{sec:sharp}

Let \(0<t<1\), take the standard simplex \(\Dt=\conv\{0,e_1,\ldots,e_n\}\), and define
\[
 K_t=\{x\in\Dt:\textstyle\sum_{j=1}^n x_j\geq t\},\qquad
 F_0=\{x\in\Dt:\textstyle\sum_{j=1}^n x_j=1\}.
\]
Extend \(K_t\) to \(t=0,1\) by \(K_0=\Dt\) and \(K_1=F_0\).

\begin{proposition}\label{prop:exact}
For \(2\leq r\leq n\),
\begin{equation}\label{eq:exact}
 b_r(K_t)=\left(\frac{1-t^n}{1-t^{n-1}}\right)^{r-1},
 \qquad \beta(K_t)=\frac{1-t^n}{1-t^{n-1}}.
\end{equation}
Moreover
\begin{equation}\label{eq:sandwich}
 \frac{n}{n-t}\leq \dS(K_t)\leq\frac{1}{1-t},\qquad
 0\leq\ZZ_m(K_t)\leq C_{n,m}t^{n-1}\quad (0<t\leq 1/2).
\end{equation}
\end{proposition}

\begin{proof}
For \(a\in[0,1]\), \(K_a=(1-a)\Dt+aF_0\). In fact a point \(x\in K_a\) with coordinate sum \(s\geq a\), \(s>0\), can be written as the sum of \(ax/s\in aF_0\) and \((1-a/s)x\in(1-a)\Dt\). The case \(s=0\) is immediate. The volume of \(c\Dt+dF_0\), for \(c,d\geq0\), is
\(\abs\Dt((c+d)^n-d^n)\). Polarizing gives
\begin{equation}\label{eq:polarize}
 V(K_{a_1},\ldots,K_{a_n})=\abs\Dt\left(1-\prod_{i=1}^n a_i\right).
\end{equation}

Each test set \(A\) can be put by translation and positive rescaling inside \(\Dt\) in contact with all its facets, preserving the quotient that defines \(b_r\). In coordinates, translate so that \(\min_A x_i=0\) for each \(i\), then divide by \(\max_A\sum_i x_i>0\). In this position let \(w(A)=\min_A\sum_i x_i\). The set \(A\) lies in \(K_{w(A)}\) and has the same support values as \(K_{w(A)}\) at the facet normals of \(K_t\). These normals are \(-e_j\) and the two unit vectors parallel to \((1,\ldots,1)\). Thus
\begin{equation}\label{eq:denom}
 L_{K_t}(A)=\abs\Dt\,(1-t^{n-1}w(A)).
\end{equation}
This follows from the surface area formula and \eqref{eq:polarize}. Replacing each \(A_i\) by \(K_{w(A_i)}\) increases the numerator by monotonicity and preserves the denominator. We therefore maximize
\begin{equation}\label{eq:quotient-ex}
 (1-t^n)^{r-1}
 \frac{1-t^{n-r}\prod_{i=1}^r a_i}{\prod_{i=1}^r(1-t^{n-1}a_i)}
 \quad\text{on}\quad [0,1]^r.
\end{equation}
This function is linear fractional in each variable separately with positive denominator. A maximum occurs at a corner. Among corners with at least one zero, one zero and \(r-1\) ones maximize the quotient. The all-ones corner gives a value smaller by a factor \((1-t^{n-r})/(1-t^{n-1})\). This proves the assertion for \(b_r\).

In the family of tests for \(\beta\), take \(x=s e_1\) for \(0<s<1-t\) and send \(s\) to \(1-t\). Then \(K_t\cap(K_t-se_1)\) tends to \(tF_0\). The projections of \(K_t\) and \(F_0\) along \(e_1\) are both the projection of \(\Dt\). The projection formula at the limit, after cancelling the segment scale, gives
\[
 \frac{V(K_t[n-2],[0,e_1],tF_0)}{L_{K_t}([0,e_1])}=t .
\]
By \eqref{eq:denom}, \(L_{K_t}(tF_0)=t\abs\Dt(1-t^{n-1})\). Thus the limit quotient is \(b_2(K_t)\), showing \eqref{eq:exact} for \(\beta\).

For the lower bound on \(\dS\), let \(s(K)\) be the Minkowski asymmetry \(\inf\{\sigma\geq1:-K\subset y+\sigma K\text{ for some }y\}\). An inclusion \(T\subset K\subset x+\lambda T\) with \(T\) a simplex implies \(s(T)\leq\lambda s(K)\) by composing the inclusions. In barycentric coordinates on \(\Dt\), \(K_t\) is specified by \(\lambda_j\geq0\) for all \(j\) and \(\lambda_0\leq1-t\). Every coordinate has minimum zero, and the coordinate maxima are \(u_0=1-t\), \(u_i=1\) for \(i\geq1\). If \(-K_t\subset y+\sigma K_t\), write \(y=-(\sigma+1)c\). For each \(x\in K_t\), \(((\sigma+1)c-x)/\sigma\in K_t\), so nonnegativity of its coordinates forces \((\sigma+1)\lambda_j(c)\geq u_j\). Summing gives \(\sigma\geq n-t\). Conversely, at \(\sigma=n-t\), choose \(\lambda_j(c)=u_j/(\sigma+1)\). All the lower coordinate constraints hold, and the upper constraint at \(j=0\) holds because \(u_0/\sigma\leq1-t\). Therefore \(s(K_t)=n-t\), and the same calculation at \(t=0\) gives \(s(\Dt)=n\). This proves the lower bound in \eqref{eq:sandwich}. For the upper bound, \(t e_1+(1-t)\Dt\subset K_t\subset\Dt\).

Finally, \eqref{eq:denom} in the normalized position and \eqref{eq:simplex-functional} imply, for all compact convex \(A\),
\[
 L_{K_t}(A)\geq (1-t^{n-1})L_{\Dt}(A).
\]
The inequality is invariant under the translations and dilations used for normalization. It also holds for singletons by translation invariance. Thus
\[
 Q_m(K_t)\subset \frac{1-t^n}{1-t^{n-1}}Q_m(\Dt),\qquad
 1+\ZZ_m(K_t)\leq
 \left(\frac{1-t^n}{1-t^{n-1}}\right)^{nm}(1-t^n)^{-m}.
\]
Here \(\ZZ_m(\Dt)=0\). The right side is \(1+O_{n,m}(t^{n-1})\), completing the proof.
\end{proof}

By \eqref{eq:exact}--\eqref{eq:sandwich}, the deficits in Theorems~\ref{thm:zhang} and \ref{thm:bezout} are \(O(t^{n-1})\) along this family, while \(\dS(K_t)-1\geq t/(n-t)\). This rules out every larger exponent. A larger exponent in \eqref{eq:main-h} would imply a larger exponent in \eqref{eq:main-z} by the support-function inclusions used in its proof, so \eqref{eq:main-h} is sharp as well.

\section{Laurent polynomial systems}

For lattice polytopes \(P_1,\ldots,P_n\subset\R^n\) let \(N(P_1,\ldots,P_n)\) be the number of isolated solutions in \((\mathbb C^*)^n\) for a generic Laurent polynomial system with these Newton polytopes. Bernshtein's theorem \cite{Bernshtein} gives \(N(P_1,\ldots,P_n)=n!V(P_1,\ldots,P_n)\). Write \(N(P[j],\ldots)\) using the repeated-argument convention.

\begin{corollary}
Let \(P\) be a full-dimensional lattice polytope, \(2\leq r\leq n\), and \(\varepsilon\geq0\). If
\[
 \frac{N(P[n])^{r-1}N(P[n-r],A_1,\ldots,A_r)}
      {\prod_{i=1}^r N(P[n-1],A_i)}
 \leq1+\varepsilon
\]
for every \(r\)-tuple of nonsingleton lattice polytopes \(A_i\), then
\(\dS(P)-1\leq C_n\varepsilon^{1/(n-1)}\). The exponent is optimal even for lattice \(P\).
\end{corollary}

\begin{proof}
The quotient equals the mixed-volume quotient defining \(b_r(P)\). Approximate arbitrary compact convex arguments by rational polytopes in Hausdorff distance, and dilate each rational polytope by an integer to obtain a lattice polytope. The quotient is unchanged by independent dilations, so the hypothesis bounds \(b_r(P)\) by continuity. Apply Theorem~\ref{thm:bezout}. For sharpness use rational \(t\downarrow0\) in Proposition~\ref{prop:exact} and dilate \(K_t\) to a lattice polytope.
\end{proof}

\section*{AI disclosure}

This project began with a human request for an original mathematics research
project. OpenAI Codex selected the specific problem, formulated the theorems,
derived the initial proofs, and wrote the first draft. Codex also reviewed the
relevant literature, rederived the principal arguments, ran exact-arithmetic
checks, and revised the manuscript. The computations tested covariogram
estimates, the comparison of the two deficits for planar polygons, and the
truncated simplex formulas. No independent human proof check or formal
verification in a proof assistant is documented for this version.

\end{document}